\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}

\title{A divergent scale anomaly beneath an unshifted breathing line:\\A peak-free calibrated density witness in two dimensions}
\author{Lin Tao\\\small Independent Researcher, Shanghai, China}
\date{25 December 2026 (Revision 3)}
\begin{document}
\maketitle
\begin{abstract}
The breathing frequency of a two-dimensional quantum gas is a valuable scale-symmetry diagnostic but is not itself an intrinsic contact measurement. For the exact two-body zero-range harmonic ground state, we prove that the unshifted center-of-mass line at \(2\omega\) carries at least \([1+\hbar\omega/(3B)]^{-1}\) of the complete size-observable \(f\)-sum, where \(B\) is the free dimer binding energy. Its unweighted and inverse-frequency spectral dominance is stronger, and the relative impulsive response is uniformly suppressed as \(O((\hbar\omega/B)^2)\), even though the intrinsic anomaly grows at least as \(2B-\hbar^2\omega^2/(3B)\). We derive a complementary peak-free estimator: a zero-mean time projection of density moments and the independently calibrated actual force profile isolates the weak contact Ward identity, avoiding derivatives of noisy instantaneous data, harmonic peak fitting and polynomial-trap truncation. For Gaussian optical plus magnetic harmonic confinement we give a global calibration derivative bound, and an explicitly labeled scale comparison using published lithium-gas trap and imaging parameters. We also solve a static one-atom position experiment in the deep two-body ground state: the exact oscillator Green kernel gives a Gaussian variance mixture, yielding sharp preparation costs $\Theta(b^2\log(1/\alpha))$ with calibrated harmonic trap and $\Theta(b^4\log(1/\alpha))$ with unknown trap or Gaussian imaging width, where $b=B/(\hbar\omega_0)$. A two-cosine log contrast cancels Gaussian blur and leading trap dependence; mean-matched least-favorable full densities give the converse. Unknown arbitrary centered blur of even vanishing second moment admits exact aliases, and paired atom coordinates remove the growing cost. A separate single-atom ground-state reference in a twice-frequency trap restores the sharp second-power order for both streams under arbitrary shared blur. Inverse-binding relative calibration tolerances separate second- and fourth-power regimes; sufficiently large inverse-binding blur drift admits an exact two-stream alias. The mathematical two-body result is exact; the general density witness applies in states satisfying the weak contact Ward identity. The scale comparison is not an analysis of raw experiment data or a claim of hardware feasibility.
\end{abstract}
\section{Problem and model}
The 2D contact deformation of the dilation algebra and its virial consequence were derived by Hofmann \cite{hofmann}. Holten et al.\ \cite{holten} and Peppler et al.\ \cite{peppler} measured breathing frequencies in near-2D gases, addressing trap calibration and axial crossover. Center-of-mass separation in finite-system breathing has also been discussed in \cite{CM}. Our question is whether an unshifted \emph{dominant} total-size response can rigorously coexist with a large intrinsic anomaly, and if so what independently calibrated density functional avoids reliance on assigning a peak. Neither the virial identity itself nor COM separation is asserted novel.

For equal masses \(m\), set \(R=(r_1+r_2)/2\), \(r=r_1-r_2\), \(M=2m,\mu=m/2\), and \(K=(m/2)\sum_i r_i^2=(M/2)R^2+(\mu/2)r^2\). The dilation operator in four configuration dimensions is \(D=-i\hbar(R\cdot\nabla_R+r\cdot\nabla_r+2)\). The 2D relative zero-range extension has boundary condition
\(\psi(R,r)=A(R)\log(|r|/a)+o(1)\) as \(r\to0\) with scattering length \(a>0\). We work first with regular decaying eigenstates in a smooth confining trap and finite superpositions, with square-integrable contact amplitudes and the regular boundary derivative remainders of the point-extension domain sufficient for the integrations below. The many-body density inference later takes the corresponding weak contact Ward identity as a hypothesis; we do not assert that all multi-contact domains are proved by this two-body argument.

\section{Weak contact Ward identity at the physical boundary}
Write the total external potential as \(\mathcal V=\sum_i V(r_i)\), and define
\[
 \mathcal B=\sum_i[2V(r_i)+r_i\cdot\nabla V(r_i)] .
\]
Away from the contact boundary the bulk commutator is \([D,H]_{\rm bulk}=i\hbar(2H-\mathcal B)\). On the punctured relative plane the Green identity for \(HD\psi_m\) versus \(H\psi_n\) contributes the inner circle
\[
 \frac{\hbar^2}{2\mu}
 \int d^2R\int_{|r|=\epsilon}
 (\psi_n^*\partial_r D\psi_m-\partial_r\psi_n^*D\psi_m)\,\epsilon d\theta.
\]
Here \(D\psi_m=-i\hbar[(R\cdot\nabla_R A_m+2A_m)\log(r/a)+A_m]+o(1)\). The logarithms cancel in the integrand, leaving \(i\hbar(\pi\hbar^2/\mu)\int A_n^* A_m\,d^2R\) in the limit. With energies \(E_n,E_m\), this gives the weak matrix identity
\[
 (E_m-E_n)D_{nm}
 =i\hbar(2E_m\delta_{nm}-\mathcal B_{nm}+\mathcal A_{nm}),\quad
 \mathcal A_{nm}=\frac{\pi\hbar^2}{\mu}\int A_n^* A_m\,d^2R .
\]
The quadratic size multiplier preserves the logarithmic contact relation, so the boundary term in \([K,H]\) vanishes and \((E_m-E_n)K_{nm}=i\hbar D_{nm}\). For \(\Omega_{nm}=(E_m-E_n)/\hbar\),
\begin{equation}
 \mathcal A_{nm}=\mathcal B_{nm}-\Omega_{nm}^2 K_{nm}-2E_m\delta_{nm}.
 \label{eq:matrix}
\end{equation}
Equivalently the weak identity is \(\ddot K=2H+\mathcal A-\mathcal B\). This fixes the sign and normalization of the positive contact form without using a bare contact-square expectation. For the standard many-body s-wave convention the contact anomaly in \cite{hofmann} is \(\hbar^2\mathcal I/(2\pi m)\). In the following, statements for many-body dynamics are conditional on that established weak Ward identity holding with finite relevant time moments; other Ward-breaking terms must be bounded separately.

\section{An anomaly can diverge beneath a dominant unshifted line}
For an isotropic harmonic trap \(V=m\omega^2 r_i^2/2\), the two-body problem separates into COM oscillator and interacting relative Hamiltonian \(H_h=H_{\rm point}+\mu\omega^2r^2/2\). The free point interaction has a single bound state of energy \(-B\), \(B=\hbar^2\kappa^2/(2\mu)>0\), \(\kappa=2e^{-\gamma_E}/a\), with normalized wavefunction \(\kappa K_0(\kappa r)/\sqrt\pi\).

\begin{theorem}
In the actual two-body harmonic ground state the fraction of the complete angular-frequency-weighted monopole measure at \(2\omega\) is at least
\[
 \frac1{1+\hbar\omega/(3B)},\qquad
 \langle\mathcal A\rangle\ge 2B-\frac{\hbar^2\omega^2}{3B}.
\]
Thus in the strict zero-range 2D model the contact anomaly diverges while an unshifted line carries asymptotically all of the \(f\)-sum. For \(B>\hbar\omega/\sqrt6\), the relative contributions to the unweighted and inverse-frequency monopole measures divided by the COM contributions are bounded by
\[
 \frac{\hbar\omega}{3B}\frac{2\omega}{G},\qquad
 \frac{\hbar\omega}{3B}\left(\frac{2\omega}{G}\right)^2,\quad
 G=\frac{B-\hbar^2\omega^2/(6B)}{\hbar}.
\]
The entire relative linear impulse response is uniformly small compared with the COM oscillation amplitude at the first of these orders.
\end{theorem}
\begin{proof}
The free dimer has \(\langle r^2\rangle=2/(3\kappa^2)\). This follows from \(\int_0^\infty xK_0(x)^2dx=1/2\), \(\int_0^\infty x^3 K_0(x)^2dx=1/3\), or directly the Schwinger integral \(K_0(x)=\tfrac12\int_0^\infty e^{-s-x^2/(4s)}ds/s\), which yields \(\int_0^\infty x^{2k-1}K_0(x)^2dx=2^{2k-3}\Gamma(k)^4/\Gamma(2k)\). Rayleigh--Ritz and \(H_{\rm point}\ge-B\) imply
\[
 -B\le E_h\le-B+\hbar^2\omega^2/(6B),\qquad
 \langle r^2\rangle_h\le 2/(3\kappa^2).
\]
The last inequality uses \(E_h\ge-B+\mu\omega^2\langle r^2\rangle_h/2\), not perturbation theory. The internal virial identity from \eqref{eq:matrix} gives \(\langle\mathcal A\rangle=4\omega^2\langle K_{\rm rel}\rangle-2E_h\), proving the displayed lower bound.

In the separated ground state the total \(K\) excites only one sector at a time. The COM radial oscillator transition has angular frequency \(2\omega\) and absolute size matrix element \(\hbar/(2\omega)\). The positive \(f\)-sum \(W_K=\sum_{n\ne0}\Omega_n|K_{n0}|^2=\hbar\langle K\rangle\) follows from the quadratic form double commutator \([K,[H,K]]=2\hbar^2K\), with no contact boundary contribution from the relative quadratic multiplier. Thus \(W_{\rm cm}=\hbar^2/(2\omega)\) and \(W_{\rm rel}\le\hbar\mu/(3\kappa^2)\), giving the fraction bound.

The free relative point extension has only one negative eigenvalue and nonnegative remaining spectrum. Adding the nonnegative harmonic potential gives second relative eigenvalue at least zero by min--max (each two-dimensional subspace has a vector orthogonal to the free dimer). All excited internal angular frequencies are therefore at least \(G\). For the positive measure \(dS=\sum |K_{n0}|^2\delta_{\Omega_n}\), this gives \(S_{\rm rel}\le W_{\rm rel}/G\) and \(\int dS_{\rm rel}/\Omega\le W_{\rm rel}/G^2\), whereas the COM contributions are \(W_{\rm cm}/(2\omega)\) and \(W_{\rm cm}/(2\omega)^2\). Finally the linear retarded impulse response of \(K\) is a sum of sine terms of amplitude \(2|K_{n0}|^2/\hbar\); the relative sector is bounded uniformly in time by \(2 S_{\rm rel}/\hbar\) compared with the COM sinusoid amplitude \(2 S_{\rm cm}/\hbar\).
\end{proof}
These are statements about oscillator strengths and a linear time trace, not peak height at unknown linewidth or nonlinear amplitude. Removing COM from the observable eliminates this particular harmonic obstruction. In actual quasi-2D systems binding energies comparable with axial confinement invalidate the strict 2D asymptotic; this theorem is not a claim that a large-N gas is a single dimer.

\section{How much static one-body data resolves a large anomaly?}
The preceding sum-rule result shows that a large anomaly can hide beneath an unshifted line. The weak temporal projection offers one alternative, but becomes insensitive when the contact is constant. Here we solve a different, explicit operational experiment in the same exact two-body harmonic ground-state model: independently prepare one dimer at a time, observe the position of one randomly selected atom (or one fixed spin), and distinguish its free binding energy \(B\) from \(2B\). The anomaly in the deep-binding regime differs accordingly; the preceding virial estimate and the same energy and size bounds give \(\langle\mathcal A\rangle=2B+O(\hbar^2\omega^2/B)\). Positional data for both atoms in the same preparation are a different, strictly richer experiment. No independence of two atoms in a single image or of many atoms in an interacting gas is assumed.

We first give an exact representation of the actual one-body ground-state density, rather than substituting a free dimer without bounding its error. Use the dimensionless relative coordinate \(x=\sqrt{\mu\omega/\hbar}\,r\), and let \(\lambda=-E_h/(\hbar\omega)\) and \(b_\omega=B/(\hbar\omega)\). The preceding energy bound gives
\[
 b_\omega-\frac1{6b_\omega}\le\lambda\le b_\omega
\]
for the deep-bound regime. Let \(H_0=(-\Delta_x+|x|^2)/2\) on the relative plane. For \(\lambda>0\) the actual logarithmic-boundary eigenfunction is proportional to the resolvent kernel \((H_0+\lambda)^{-1}(x,0)\). In fact the logarithmic singularity makes \((H_0+\lambda)\psi\) a distribution proportional to \(\delta_0\); the remaining \(L^2\) solution of the homogeneous oscillator equation at negative energy vanishes. The proportionality factor fixes normalization and the prescribed scattering length. The standard oscillator heat kernel at \((x,0)\) gives the representation
\[
 \psi_\lambda(x)=C_\lambda\int_0^\infty
     \frac{e^{-\lambda t}}{\sinh t}
     \exp[-\tfrac12|x|^2\coth t]\,dt .
\]
Exact trapped point-interaction spectra and their boundary regularization are classical~\cite{busch,rontani}; the use here is of the exact positive density mixture and its distinguishability, not a new solution of the trapped spectrum.

Square this integral and normalize the two-dimensional density. Given \(t,s>0\), the conditional \(x\) density is a centered isotropic Gaussian of per-coordinate variance \((\coth t+\coth s)^{-1}\). The weight after integrating the Gaussian is proportional to
\[
 \frac{e^{-\lambda(t+s)}}{\sinh t\sinh s(\coth t+\coth s)}
 =\frac{e^{-\lambda(t+s)}}{\sinh(t+s)} .
\]
Consequently in variables \(S=t+s,\ U=t/S\), \(U\) is uniform on \([0,1]\), independent of \(S\) with density proportional to \(S e^{-\lambda S}/\sinh S\). Define
\[
 v(S,U)=\frac{\sinh(US)\sinh((1-U)S)}{\sinh S}.
\]
The COM oscillator is independent and exactly Gaussian of per-coordinate variance \(\sigma_\omega^2=\hbar/(4m\omega)\). A single atom position \(Y=R\pm r/2\) thus has the exact Gaussian variance mixture
\begin{equation}\label{eq:mixture}
 Y\mid S,U\ \sim N_2(0,V I),\qquad
 V=\sigma_\omega^2[1+2v(S,U)] .
\end{equation}
Both spin-resolved marginals agree. Positivity justifies the mixture integration at the logarithmic point singularity. Useful bounds are \(0\le v\le1/2\) by \(\coth t\ge1\), and \(v\le SU(1-U)\) by \(\coth t\ge1/t\).

For every fixed nonnegative integer \(j\) the normalization and moment expansion follow from \(S/\sinh S=1+O(S^2)\) near zero and exponential domination:
\[
 \mathbb E S^j=j!\lambda^{-j}(1+O(\lambda^{-2})).
\]
Also \(\Pr(S>s_0)\le C e^{-\lambda s_0}\) for any fixed \(s_0>0\), uniformly as \(\lambda\to\infty\), since \(S/\sinh S\le1\), with a denominator comparable to \(1/\lambda\). The expansion \(v=SU(1-U)+O(S^3)\) is uniform for \(U\in[0,1]\) at small \(S\). Integrating and using \(\int_0^1 U(1-U)dU=1/6\), \(\int_0^1 U^2(1-U)^2dU=1/30\) gives
\begin{align}
 \mathbb E v&=\frac1{6\lambda}+O(\lambda^{-3}),&
 \mathbb E v^2&=\frac1{15\lambda^2}+O(\lambda^{-4}),\\
 \operatorname{Var}(v)&=\frac7{180\lambda^2}+O(\lambda^{-4}),&
 \mathbb E|v-\mathbb Ev|^3&=O(\lambda^{-3}).
 \label{eq:vmom}
\end{align}
The last two assertions use the positive bounds on \(v\); the tail outside a fixed small \(S\) interval is exponentially small. In particular the leading one-body variance increment and the leading variance of its Gaussian variance mixture are
\begin{align}
 \bar V=\mathbb EV&=\frac{\hbar}{4m\omega}+
             \frac{\hbar^2}{12mB}+O(B^{-3}),\\
 \operatorname{Var}(V)&=\frac{7\hbar^4}{720m^2B^2}+O(B^{-4}).
 \label{eq:Vmom}
\end{align}
The \(O\) estimates in physical units are uniform on any compact positive frequency interval, with \(m,\hbar\) fixed. Notably both displayed interaction-dependent leading terms are independent of trap frequency. The second equation is not the variance of \(Y\): it is the non-Gaussianity from the hidden mixture, physically distinct from a breathing peak or a mean radius.

\begin{theorem}[Sharp preparation count with and without a trap calibration]\label{thm:static}
Fix a known center and nominal radial frequency \(\omega_0>0\), write \(b=B/(\hbar\omega_0)\), and let \(b\to\infty\). The two hypotheses have free binding energies \(B\) and \(2B\). Each observation is one position drawn from the actual one-body ground-state density in an independently prepared dimer. In a known isotropic harmonic trap, the minimax number of preparations for both errors at most \(\alpha\le1/4\) has order
\[
     \Theta(b^2\log(1/\alpha)).
\]
If the radial frequency is instead an unknown nuisance in a fixed compact interval with \(\omega_0\) in its interior (the two hypotheses may have different nuisance values), the sharp order is
\[
     \Theta(b^4\log(1/\alpha)).
\]
The latter upper bound continues to hold if an independent centered isotropic Gaussian imaging error has unknown per-coordinate variance in a fixed bounded interval. If the trap is known but this Gaussian blur is unknown in a fixed interval of positive width, the same fourth-power order is sharp. Constants may depend on the declared interval and \(m,\omega_0,\hbar\), but not \(b,\alpha\). With known fixed Gaussian blur the calibrated second-power order is unchanged.
\end{theorem}

\begin{proof}[Upper bounds]
Let \(\sigma_0^2=\hbar/(4m\omega_0)\) and \(t=\sigma_0^{-2}\), a fixed reciprocal squared length. In \eqref{eq:mixture} use the characteristic statistic \(\varphi(t)=\mathbb E\cos(\sqrt{2t}\,Y_1)=\mathbb E e^{-tV}\), and likewise at \(2t\). Gaussian blur of variance \(d\ge0\) only replaces \(V\) by \(V+d\). Its characteristic factor \(e^{-td}\) cancels exactly from
\[
 \mathcal L(t)=\log\varphi(2t)-2\log\varphi(t).
\]
For all admitted nuisance values with \(\omega\) bounded away from zero, the mixture variances are bounded, so both characteristics are uniformly bounded below by a positive constant. By Taylor expansion of \(e^{-t(V-\bar V)}\), with a uniform third-order remainder since \(V\) is bounded, followed by \(\log(1+x)=x+O(x^2)\), equations~\eqref{eq:vmom}--\eqref{eq:Vmom} give
\[
 \mathcal L(t)=t^2\operatorname{Var}(V)+O(b^{-3})
             =\frac7{45b^2}+O(b^{-3}).
\]
The leading term does not depend on the unknown trap or Gaussian imaging variance. Replacing \(B\) by \(2B\) yields \(7/(180b^2)+O(b^{-3})\); the separation is \(7/(60b^2)+O(b^{-3})\), uniformly across nuisances. A threshold between the leading values with a fixed \(O(b^{-2})\) margin is valid for sufficiently large \(b\). Estimate the two bounded cosines using the same independent one-position preparations, apply Hoeffding and a union bound, and use the uniformly bounded derivative of log on the stipulated positive range. This gives the fourth-power upper bound without assuming that the two cosine values within a shot are independent. If the trap and Gaussian blur are known, \(\varphi(t)=e^{-t(\sigma_\omega^2+d)}[1-t\hbar^2/(12mB)+O(B^{-2})]\); the two energies have an order-\(b^{-1}\) gap, and just one bounded cosine gives the second-power bound.
\end{proof}

\begin{proof}[Matching all-position lower bounds]
We need a bound for the entire two-dimensional position distribution, not only the selected moments. For clarity work in units scaled by \(\sigma_0\) (a fixed known change of variables). Denote by \(G_w(y)\) the centered isotropic two-dimensional Gaussian density of per-coordinate variance \(w\). In the mixture \eqref{eq:mixture}, adding a fixed bounded blur if present just adds its variance. Let \(Q=G_{\bar V}\) with the true full mean of the random variance (including this blur).

We claim, uniformly over the frequency and bounded Gaussian blur prior,
\begin{equation}\label{eq:hell}
 \mathsf h(P_{B,\omega},G_{\bar V})=O(b^{-2}),\qquad
 \mathsf h(P,Q)=\|\sqrt{p}-\sqrt q\|_{L^2}
\end{equation}
where \(P_{B,\omega}\) here denotes the observed atom law, including the specified blur. Indeed discard \(S>s_0\) with fixed \(0<s_0\le1/2\), of exponentially small probability \(\epsilon_b\), and renormalize the mixture on the retained part. Its Hellinger distance from the original is at most \(\sqrt{2\epsilon_b}\) (squared Hellinger is bounded by twice TV). The retained variances satisfy \(V+d\le(1+s_0/2)\sigma_\omega^2+d\le1.25(\sigma_\omega^2+d)\le1.25\bar V\), and all variances and means remain in one compact positive interval. The first two Gaussian variance derivatives are polynomial factors in \(|y|^2\) times \(G_w(y)\), with uniformly bounded weighted norms in \(L^2(G_{\bar V}^{-1}\,d^2y)\) along the segments from retained \(w\) to \(\bar V\). To see this explicitly, the squared norm has a polynomial times \(\exp[-|y|^2(1/w-1/(2\bar V))]\), with the coefficient uniformly positive because \(w\le1.25\bar V\). Taylor expand \(G_w\) at the full \(\bar V\) in that weighted norm. The first-order average cancels up to \(O(\epsilon_b)\) because the conditional retained mean differs from the full mean by at most a bounded multiple of the discarded mass. The averaged second-order remainder is bounded by \(C\mathbb E_{\rm retained}|w-\bar V|^2=O(b^{-2})\) by \eqref{eq:Vmom}. Thus the weighted density difference is \(O(b^{-2})\). The inequality \(|\sqrt p-\sqrt q|\le|p-q|/\sqrt q\) and the discarded-tail triangle prove \eqref{eq:hell}. This avoids assuming that the untruncated mixture, whose variance can approach twice the COM variance, has a uniform Gaussian-weighted square-integrable density ratio.

For the known trap and known blur case the two full mean variances differ by \(O(b^{-1})\). Gaussian Hellinger distance is Lipschitz in variance on the compact interval, either by its explicit affinity or the weighted first derivative just used. Equation~\eqref{eq:hell} and the triangle inequality give \(\mathsf h(P_B,P_{2B})\le Cb^{-1}\).

To obtain the stricter lower bound for unknown trap, take \(B,\omega_0\) and \(2B,\omega'\). At \(\omega'=\omega_0\), equation~\eqref{eq:Vmom} gives a positive \(B\)-minus-\(2B\) mean variance difference \(\hbar^2/(24mB)+O(B^{-3})\). Decreasing \(\omega'\) from \(\omega_0\) by a sufficiently large constant times \(b^{-1}\) increases the harmonic mean variance by more than this difference. The mean variance is continuous in \(\omega'\): the energy is locally continuous by the variational principle comparing the two harmonic terms using the finite uniformly bounded ground-state size, and the exact normalized mixture integrals are continuous in \(\lambda>0\). Thus an admitted \(\omega'=\omega_0+O(b^{-1})\) exists making the two full means exactly equal. Use zero Gaussian blur in both hypotheses if admitted, or one fixed admitted value. Equation~\eqref{eq:hell} for each law and their common Gaussian gives \(\mathsf h(P_{B,\omega_0},P_{2B,\omega'})\le Cb^{-2}\). For a known trap but an unknown Gaussian blur interval of positive width, take one interior blur variance and increase the \(2B\) blur by the actual small positive difference of the unblurred mean variances; this matches the full mean exactly and gives the same Hellinger bound.

For independent preparations the affinity \(\mathrm{Aff}(P,Q)=1-\mathsf h(P,Q)^2/2\) multiplies. If both errors are at most \(\alpha\), total variation is at least \(1-2\alpha\). Since \(\mathrm{TV}\le\sqrt{1-\mathrm{Aff}^2}\), \(n\) preparations require \(\mathrm{Aff}(P,Q)^{2n}\le4\alpha(1-\alpha)\). For the exhibited pair the affinity is at least \(1-Cb^{-2}\) or \(1-Cb^{-4}\), respectively. For large \(b\) taking logs yields the claimed second- or fourth-power lower order, with \(\log[1/(4\alpha(1-\alpha))]\) comparable to \(\log(1/\alpha)\) on \(0<\alpha\le1/4\). These least-favorable comparisons constrain every test on the entire one-position data, not just on the chosen Fourier features.
\end{proof}

\paragraph{Why the imaging shape prior matters.}
A centered blur with unknown distribution and only an upper bound on second moment is a materially different nuisance. With even the actual trap fixed, denote the relative shifts of one atom by \(Z_B=r_B/2\) and \(Z_{2B}=r_{2B}/2\). They are centered isotropic with per-coordinate second moment \(O(B^{-1})\). Under \(B\), let the independent additive imaging error have the law of \(Z_{2B}\); under \(2B\), give it the law of \(Z_B\). Both are admissible under any fixed positive second-moment cap at sufficiently large binding. The entire observed position law is then in both cases the convolution
\[
 G_{\sigma_\omega^2} *\mathcal L(Z_B)*\mathcal L(Z_{2B}).
\]
These are exact independent-error alternatives, not a leading-order cancellation. Thus without shape calibration no number of one-position preparations can uniformly distinguish the two binding energies. This obstruction permits different unknown imaging distributions under the two hypotheses; it is not asserted for one independently measured and fixed point-spread function. The two-cosine witness cancels Gaussian blur, not arbitrary blur.

\paragraph{Richer coordinate access.}
If the two in-situ atom positions are observed in the same freshly prepared dimer without imaging error, their difference is the actual relative coordinate, with no COM blur. In the dimensionless variable \(\sqrt{\mu B}\,r/\hbar\), its per-coordinate variance conditional on the mixture is \(b_\omega v\) under \(B\), and tends in distribution to \(XU(1-U)\), with \(X\) exponential of mean one and \(U\) uniform. Under \(2B\) the same scaling gives one half that limit. Indeed \(\lambda S\) converges to this exponential law by the exact density above, and \(\lambda v-\lambda SU(1-U)\to0\) in probability. The limiting bounded cosine means at any fixed nonzero scaled wave number differ strictly (positive random variance), uniformly over the compact trap prior. Hence \(O(\log(1/\alpha))\) independent paired preparations suffice at large \(b\), with no growing binding-energy power. This illustrates why counting two coordinate samples of the same pair as two independent marginal samples would fundamentally change the resource comparison.

\paragraph{Scale illustration, not experimental data.}
In the units of the radial frequency \(2\pi\,22.5\) Hz reported in~\cite{holten}, \(b=10\) corresponds to \(B/h=225\) Hz (well below the quoted \(7.14\) kHz axial frequency for this illustrative scale). At nominal trap and zero blur the leading uncalibrated two-cosine log contrast is \(7/(60b^2)\simeq0.00117\). For a centered Gaussian with variance \(\sigma_0^2\), the covariance of the two cosine features follows from the cosine product identity. The corresponding log-combination delta-method per-preparation variance is about \(7.4011\). A simple normal-approximation comparison at 5\% error on each simple hypothesis would then suggest roughly \(5.9\times10^7\) one-position independent preparations at that leading-order nominal contrast. This is not a necessary nonasymptotic count or a hardware claim: \(b=10\) has finite-binding corrections, actual imaging changes the distributions, and optimized estimators need not share this prefactor. The observed many-body gas in~\cite{holten} is not this dimer ensemble. The calculation illustrates why the sharp power law alone does not make the new static witness experimentally cheap. The strict 2D limit \(b\to\infty\) at fixed axial confinement is not a realistic quasi-2D limit.

\section{A reference atom replaces imaging-shape calibration}
\label{sec:reference}
The exact convolution alias above would make one-position imaging useless without additional calibration, even though the ideal paired-coordinate experiment works. Here we ask whether an independently prepared single reference atom, imaged with the same unknown channel, restores the calibrated rate without measuring relative coordinates. Validation and repeated-measurement data are familiar tools for deconvolution~\cite{DHM}; our question is the resource tradeoff for the binding decision in this particular physical mixture, with a reference oscillator whose variance is tied to the actual COM width. We use just bounded low-frequency characteristics and do not reconstruct the imaging kernel.

Maintain the exact dimer hypotheses, known common center and compact positive prior for its frequency \(\omega\). Prepare an independent centered single atom of the same mass \(m\) in a two-dimensional isotropic harmonic ground state of frequency \(\Omega\). Its per-coordinate positional variance is \(a=\hbar/(2m\Omega)\). A reference at \(\Omega=2\omega\) has \(a=\sigma_\omega^2\), exactly the dimer's COM variance even when its absolute frequency is unknown. The observations are two independent streams of sizes \(n_D,n_R\): one dimer atom per preparation and one reference atom per preparation. Each is convolved with the same unknown independent additive position error \(Z\), which may be non-Gaussian, anisotropic or asymmetric, with \(\mathbb E|Z|^2\le M\) for a fixed positive \(M\). Equality of the error law refers to the signal/reference streams within a given physical hypothesis; it need not be the same law in two competing nuisance worlds. This is a shared-channel assumption to be checked independently, not a claim that changing the trap automatically preserves the imaging response.

Let \(t=k^2/2>0\) be fixed sufficiently small that \(2k^2M\le1\). Write \(z(t)=\operatorname{Re}\mathbb E e^{ikZ_1}\) with the corresponding \(k=\sqrt{2t}\), and use the same convention for \(z(2t)\). Both are at least \(1/2\), from \(1-\cos x\le x^2/2\). From \eqref{eq:mixture}, write \(W_B=2\sigma_\omega^2v\) for the random per-coordinate variance of the relative contribution to an atom. The two observed cosine means are exactly
\begin{align}
 D(t)&=z(t)e^{-t\sigma_\omega^2} L_B(t),&
 R(t)&=z(t)e^{-ta},&
 L_B(t)&=\mathbb E e^{-t W_B}.
 \label{eq:refchars}
\end{align}
The same holds at \(2t\). The means are bounded below uniformly on any admitted compact frequency prior for both oscillators. This only needs the real characteristic factor: no error symmetry or measured point-spread distribution is assumed. The physical COM and relative contributions are individually centered and isotropic. Equations~\eqref{eq:vmom}--\eqref{eq:Vmom} give uniformly
\[
 L_B(t)=1-\frac{t\hbar^2}{12mB}+O(B^{-2}) .
\]

\begin{theorem}[Two-stream calibration at sharp cost]\label{thm:ref}
Fix \(b=B/(\hbar\omega_0)\to\infty\), with \(\omega_0\) an interior nominal frequency in the dimer prior, and error tolerance \(0<\alpha\le1/4\). The reference frequency has a known relative calibration, \(\Omega=2\omega\), and the shared additive imaging error has the stated positive second-moment allowance but otherwise arbitrary law. Both
\[
       n_D=\Theta(b^2\log(1/\alpha)),\qquad
       n_R=\Theta(b^2\log(1/\alpha))
\]
are sufficient jointly and necessary separately in the fixed-budget minimax experiment. In particular arbitrarily many signal positions alone do not remove the reference-shot lower bound.
\end{theorem}
\begin{proof}
Put \(q_b=1-t\hbar^2/(16mB)\). Then \(D(t)-q_b R(t)=R(t)(L_B(t)-q_b)\) when \(a=\sigma_\omega^2\). Under \(B\) its leading term is \(-R(t)t\hbar^2/(48mB)\); under \(2B\) it has the opposite sign and the same leading magnitude, uniformly bounded below by a fixed constant times \(b^{-1}\). Use the sign of the difference of the two empirical bounded cosine means with coefficient \(-q_b\). Hoeffding on the independent samples, followed by a union bound, gives the two sufficient shot budgets. No division by an empirical small characteristic or fitting of an imaging width is necessary.

For a separate signal budget lower bound, set the actual dimer frequency equal under both hypotheses and use the same (e.g.\ zero) blur. The reference distributions are identical. The calibrated lower Hellinger bound from Theorem~\ref{thm:static} applies to the complete signal data: the signal affinity is at least \(1-Cb^{-2}\). Its product affinity over \(n_D\) observations is unchanged by adding any number of identical-reference observations, so \(n_D\ge c b^2\log(1/\alpha)\) as before.

For the reference budget, fix the same actual dimer frequency and the exact frequency ratio in both hypotheses. Let \(S_B\) be a draw of the centered relative positional contribution \(r/2\) to a dimer atom at energy \(B\), independently of all other variables. Its centered isotropic law is a mixture of Gaussians with variance \(W_B\). In the \(B\) world set the common blur in both streams to \(Z_0+S_{2B}'\); in the \(2B\) world set it to \(Z_0+S_B'\), with the primes denoting independently drawn variables. \(Z_0\) can be a fixed centered isotropic Gaussian with per-coordinate variance \(\tau^2>0\) strictly inside the second-moment budget \(M\). Since \(\mathbb E W_B=O(b^{-1})\), both unknown blur laws are admitted for large enough \(b\). Commutativity of convolution makes the entire signal laws identical:
\[
 G_{\sigma_\omega^2+\tau^2} *\mathcal L(S_B)*\mathcal L(S_{2B}).
\]
The reference laws are \(G_{\sigma_\omega^2+\tau^2}*\mathcal L(S_{2B})\) and \(G_{\sigma_\omega^2+\tau^2}*\mathcal L(S_B)\), respectively. Squared Hellinger distance is convex in a density argument (affinity is concave). For a Gaussian variance perturbation \(w\ge0\) the squared Hellinger distance to \(G_{a_0}\) for \(a_0=\sigma_\omega^2+\tau^2>0\) is bounded by \(C w^2\) on the bounded variance range, by the smooth explicit Gaussian affinity. Equations~\eqref{eq:vmom} imply \(\mathbb E W_B^2=O(b^{-2})\), so each reference distribution is at Hellinger distance \(O(b^{-1})\) from the common baseline. The triangle inequality gives the same distance order between the two reference laws. Product affinity with identical signals now forces \(n_R\ge c b^2\log(1/\alpha)\), independent of \(n_D\). These are two possibly different least-favorable pairs, as appropriate for separate minimax necessary budgets.
\end{proof}

\subsection{Relative frequency calibration has a genuine statistical threshold}
An unknown reference frequency need not reproduce the COM width. Suppose the reference is known to lie in a fixed compact positive prior containing a neighborhood of \(2\omega_0\), with the additional relative calibration tolerance
\[
 \left|\frac{\Omega}{2\omega}-1\right|\le \eta_b .
\]
The tolerance \(\eta_b\) may depend on nominal binding \(b\). All actual frequencies remain in their stipulated compact intervals. Keep arbitrary shared blur with the same \(M>0\).

\begin{theorem}[Frequency-accuracy regimes]\label{thm:refcal}
There are positive constants \(c,C\) such that:
\begin{enumerate}
\item If \(\eta_b\le c/b\), the two second-power budgets in Theorem~\ref{thm:ref} still suffice and are necessary in order.
\item If \(\eta_b\ge C/b\), both budgets instead have sharp order \(b^4\log(1/\alpha)\). No absolute calibration of either frequency or Gaussian-shape assumption on the common blur is needed for the upper bound.
\end{enumerate}
We give separated small- and large-constant regimes, not the precise transition constant at tolerance proportional to \(b^{-1}\). If the actual ratio is freely unknown within the fixed prior, the second regime applies.
\end{theorem}
\begin{proof}
In the first regime, \(a-\sigma_\omega^2=O(\eta_b)\) with constants fixed by the compact frequency interval. Equation~\eqref{eq:refchars} and the smooth Gaussian characteristic bound show that the empirical-sign population gap in Theorem~\ref{thm:ref} is perturbed by at most a fixed multiple of \(\eta_b\). Choose \(c\) small compared to the uniform \(b^{-1}\) margin. The exact-ratio lower-bound pairs remain admissible.

For the second regime upper bound use the same two frequencies \(t,2t\) and both streams. Compute
\begin{align}
 \mathcal L_{\rm ref}(t)
 &=\log D(2t)-2\log D(t)-\log R(2t)+2\log R(t)\\
 &=\log L_B(2t)-2\log L_B(t).
\end{align}
The shared error factors cancel exactly, regardless of their shape; the unknown mismatch of the two Gaussian variances also cancels. By the earlier expansion using \(\operatorname{Var}(W_B)=\operatorname{Var}(V)\), this is \(t^2(7\hbar^4/(720m^2B^2))+O(b^{-3})\). Its gap between \(B\) and \(2B\) is a positive constant times \(b^{-2}\), uniformly in both nuisance frequencies and common blur. The fixed positive lower bounds on all four means allow Lipschitz estimates for their logs and a union bound with Hoeffding. Thus both budgets \(O(b^4\log(1/\alpha))\) suffice.

For the separate signal budget converse, use the mean-matched dimer traps \(\omega_0,\omega'\) from the proof of Theorem~\ref{thm:static}, where \(\omega'-\omega_0=O(1/b)\). Choose one fixed reference trap \(\Omega=2\omega_0\) and one fixed blur in both worlds. The new relative ratio error is at most \(C_1/b\); the reference laws are identical, and the two signal Hellinger distances from their common mean Gaussian are \(O(b^{-2})\). Therefore \(n_D=\Omega(b^4\log(1/\alpha))\).

For the separate reference budget converse, fix the dimer frequency \(\omega_0\) and the two swapped common-blur laws of Theorem~\ref{thm:ref}, which give identical dimer laws. In the \(B\) world take reference per-coordinate variance \(a_1=\sigma_{\omega_0}^2\). In the \(2B\) world choose
\[
 a_2=a_1+\mathbb E W_{2B}-\mathbb E W_B,
\]
so the full reference variance means (including \(\tau^2\)) match exactly. This remains positive and is physically realized by \(\Omega_2=\hbar/(2m a_2)\), so the ratio error is at most \(C_2/b\); the prior contains these frequencies at large \(b\). The reference mixture variances are \(a_1+\tau^2+W_{2B}\) and \(a_2+\tau^2+W_B\). Each law is within \(O(b^{-2})\) Hellinger distance of the common mean Gaussian: the proof of \eqref{eq:hell} uses only compact positive base variance, exponentially small large-\(S\) tail, and variance-of-variance \(O(b^{-2})\), all unchanged by these deterministic offsets. Choose the fixed retained $S$ cutoff sufficiently small that the added random variance on that event is less than half the smallest admitted base variance, as required for the weighted Gaussian Taylor norm. Consequently the reference affinity is at least \(1-C'b^{-4}\) while the signal affinity is one. The product-affinity lower bound gives \(n_R=\Omega(b^4\log(1/\alpha))\). Taking \(C\ge\max(C_1,C_2)\) completes both separate lower bounds.
\end{proof}

\subsection{When the blur is not shared}
Even a perfect frequency ratio is not enough if the imaging changes substantially between streams. If the actual signal and reference blur real characteristic factors differ by at most \(c'/b\) at the one chosen \(k\), with a sufficiently small fixed \(c'\), the one-cosine population contrast of Theorem~\ref{thm:ref} is changed by at most a small multiple of \(b^{-1}\). This follows directly by subtracting the two versions of \eqref{eq:refchars}; it also permits the small frequency mismatch of Theorem~\ref{thm:refcal} if the combined error budget lies below the same margin. It gives a sufficient, not automatically available, calibration tolerance.

Conversely allow distinct blur laws in the two streams, with moment bounds as before. Use the swapped convolution errors for the dimer stream in Theorem~\ref{thm:ref}, but use the same \(Z_0\) alone for the reference in both worlds and exact frequency ratio. The two full signal distributions match across hypotheses and so do the reference distributions. The within-world difference between the blur characteristic functions, uniformly for every spatial frequency vector \(k\), is bounded by
\[
 \left|e^{-\tau^2|k|^2/2}
     (\mathbb E e^{-W_B|k|^2/2}-1)\right|
 \le \frac{\mathbb E W_B}{\exp(1)\tau^2}=O(b^{-1}),
\]
and similarly with \(2B\). This uses \(1-e^{-x}\le x\), the maximum of \(u e^{-\tau^2 u}\), and the same fixed positive Gaussian smoothing inside the positive moment allowance. There is an exact two-stream alias even if both stream budgets are unlimited once a sufficiently large constant times \(b^{-1}\) drift is allowed. Thus for the second-power scheme common-mode agreement must be established at an inverse-binding scale, not merely asserted from a nonzero imaging efficiency. This counterexample uses distinct signal/reference blur laws within a hypothesis; it is excluded by the shared-blur premises of both theorems.

\paragraph{Reference scale illustration.}
At the nominal radial frequency of~\cite{holten}, \(22.5\) Hz, the required reference trap frequency is \(45\) Hz. For a theoretical \(b=10\) dimer with zero actual blur, take \(t=1/\sigma_0^2\), \(D(t)\sim e^{-1}(1-1/(3b))\), \(R(t)=e^{-1}\). The leading contrast difference between \(B\) and \(2B\) is \(e^{-1}/(6b)\simeq0.00613\). The Gaussian-limit variance of each bounded cosine is \((1+e^{-4})/2-e^{-2}\); with equal stream budgets the leading contrast variance is approximately \(0.748/n_D\). A simple normal-approximation nominal 5\% simple-hypothesis comparison thus suggests about \(2.15\times10^5\) preparations \emph{per stream}. It is markedly smaller in order than the one-stream fourth-power estimate, but remains substantial. The illustration takes the exact ratio and negligible blur and is not a rigorous finite-\(b\) sample-size prediction, minimum prefactor, an experimental implementation or an inference about the published many-body images. The independent reference preparation, relative frequency control and common blur need separate validation.

\section{A peak-free contact projection}
Suppose the trap is time independent after preparation, particle number is fixed, and the Ward identity holds for the evolving state (as a weak identity suffices). Define \(n_t(x)\) as the total one-body density, \(K(t)=\tfrac m2\int |x|^2 n_t(x)\,d^2x\), and \(b_V(x)=2V(x)+x\cdot\nabla V(x)\). Write \(n_w(x)=\int_0^T w(t)n_t(x)\,dt\). For any real \(C^2\) temporal weight with \(w=w'=0\) at both endpoints and \(\int w=0\), integration by parts gives
\begin{equation}\label{eq:projection}
 \mathcal A_w:=\int_0^T w(t)\langle\mathcal A\rangle_t\,dt
 =\int_0^T w''(t)K(t)\,dt
   +\int_{\mathbb R^2} b_V(x)n_w(x)\,d^2x.
\end{equation}
The conserved energy drops out. This identity uses the density rather than a fitted radius, with no assumption of a single breathing pole or an equation of state. It detects a temporal projection of the contact form, not the absolute contact; an anomaly constant in time is invisible. To recover the static mean requires additional information such as the energy. For \(N>2\) the statement is conditional on the corresponding many-body contact Ward identity, not a new proof of its general operator domain.

For a reference harmonic frequency \(\omega_R\), combine the two terms in the numerically possibly better conditioned form
\[
 \mathcal A_w=\int(w''+4\omega_R^2w)K
 +\int(b_V-2m\omega_R^2|x|^2)n_w.
\]
If the measured quantities are \(\widehat K,\widehat n_w,\widehat b_V\), with certified absolute errors, the uncertainty is bounded above by
\begin{align*}
 &\int |w''+4\omega_R^2w|\,|\widehat K-K|\\
 &+\int |\widehat b_V-2m\omega_R^2|x|^2|\,|\widehat n_w-n_w|\\
 &+\int|\widehat b_V-b_V|\,|n_w|.
\end{align*}
One may replace the unknown absolute density projection in the last term by a certified envelope. Sampling quadrature, omitted image tails, particle loss and any extra Ward terms require their own bounds. A statistically or deterministically certified nonzero result rejects the zero-anomaly Ward null under this model, not every possible finite-range or quasi-two-dimensional mechanism.

\section{Trap-shape calibration and a scale check}
Consider the isotropic illustrative optical plus magnetic trap
\[
 V(r)=\frac12m\omega_m^2r^2+
 \frac14m\omega_o^2w_0^2(1-e^{-2r^2/w_0^2}).
\]
For \(\theta=w_0^{-2}\), \(z=2\theta r^2\) and \(F(z)=1+(z-1)e^{-z}\),
\[
 b_V=2m\omega_m^2r^2+\frac{m\omega_o^2}{2\theta}F(z).
\]
Here \(0\le F(z)\le2z\), \(|F''(z)|\le3\), and
\(zF'(z)-F(z)=\int_0^z tF''(t)\,dt\).
Hence the global derivative bound \(|\partial_\theta b_V|\le3m\omega_o^2r^4\) follows without truncating the optical potential. Between two calibrated parameter sets,
\[
 |\delta b_V|\le
 2m(|\delta\omega_m^2|+|\delta\omega_o^2|)r^2
 +3m\omega_{o,\max}^2|\delta\theta|r^4 .
\]
The optical term itself is bounded by \(m\omega_o^2w_0^2(1+e^{-2})/2\). Thus count tails and second moments can also control missing image regions. A purely Gaussian potential saturates at infinity; it alone does not confine a normal thermal state on the plane. Anisotropy of actual crossed beams must be calibrated separately.

Holten et al.~\cite{holten} report a lithium gas with approximately \(10^4\) atoms per spin, radial and axial frequencies \(2\pi(22.5\,\mathrm{Hz})\) and \(2\pi(7.14\,\mathrm{kHz})\), a fitted width of about \(65\,\mu\mathrm m\), relative width oscillation \(8\%\), and roughly 20 images per hold time in steps of \(2\,\mathrm{ms}\) up to \(0.4\,\mathrm s\). Their optical component has reported frequency \(2\pi(19.51\pm0.06)\,\mathrm{Hz}\), waist near \(600\,\mu\mathrm m\) with approximately \(20\%\) uncertainty. We use these scales for a sensitivity calculation, not an analysis of unavailable images. For an illustrative isotropic Gaussian density of per-axis standard deviation \(s\), put \(h=4s^2/w_0^2\). Elementary radial integration gives
\[
 \int b_{V,o}n=\tfrac12Nm\omega_o^2w_0^2
 [1-(1+h)^{-2}].
\]
The derivative of the full trap term with respect to \(s^2\), normalized by its harmonic value, is \(1-f_o[1-(1+h)^{-3}]\), where \(f_o=(19.51/22.5)^2\).
\begin{center}
\begin{tabular}{r|rrr}
 Waist (\(\mu\mathrm m\)) &480&600&720\\ \hline
 Normalized slope &0.856148&0.903325&0.931011
\end{tabular}
\end{center}
These model variations exceed the squared-frequency fraction \(0.0201\) of a hypothetical \(1\%\) upward frequency shift. This does not invalidate the experiment, which independently calibrated its anharmonic correction. It shows why an application of \eqref{eq:projection} needs a measured trap kernel. The waist alone, linearized at the nominal values, could admit about \(23\%\) relative uncertainty in \(\theta\) if assigned the entire \(0.0201\) budget; the allocation shrinks with other error sources.

For illustration, a harmonic sinusoid with \(8\%\) width amplitude has relative second-moment amplitude about \(0.16\); a \(1\%\) shifted frequency would produce a projected normalized Ward signal of order \(0.003216\) when the weight selects that component. For \(T=0.4\,\mathrm s\) and \(\Omega_R/(2\pi)=45\,\mathrm{Hz}\), the endpoint-compatible zero-mean weight \(w=(2/T)[\cos(\Omega_Rt)-\cos(2\pi t/T)]\) spans 18 reference cycles. Its combined kernel satisfies \(\|w''+\Omega_R^2w\|_1/\Omega_R^2=(4/\pi)(1-1/18^2)=1.2693\). With half the illustrative target allocated to a uniform second-moment systematic error, the required relative precision is about \(0.127\%\). Actual projection at a shifted frequency depends on the weight overlap. If independent Gaussian atom locations and images were ideal, 200 time points, 20 images each and \(N=20000\) give normalized projection standard error about \(1.58\times10^{-4}\); actual imaging correlation, density profile, point-spread function and quadrature error can change this substantially. No real trial requirement is inferred.

\section{Scope and comparison}
The known two-dimensional anomaly changes the dilation Ward identity~\cite{hofmann}; breathing-frequency observations~\cite{holten,peppler} provide physically useful diagnostics. The contribution here is a quantified exact false-negative mechanism for a full positive size spectral sum, an exact static one-position resource law with matching calibrated and uncertain-trap obstructions, the sharp costs and calibration thresholds of a separate reference atom, and blur counterexamples, together with a direct weak-form observable and explicit global trap-kernel error bound. The theorem does not show that existing experiments suffered this mechanism, prove a universal many-body response inequality, or attribute every nonzero contact projection exclusively to the zero-range anomaly. The numerical example is a sensitivity check, not new experimental data.

\section*{Author disclosure}
The author formulated the research questions and directed the research. The AI assistant carried out the research and drafted most of the manuscript under the author's direction. The author personally checked and understood some, but not all, parts of the work.

\end{document}